\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,array,graphicx,booktabs,microtype}
\usepackage[margin=27mm,headheight=14pt,headsep=14pt,footskip=27pt]{geometry}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{pine}{HTML}{145E57}
\definecolor{charcoal}{HTML}{171D20}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\panel}[1]{\par\smallskip\noindent{\color{pine}\sffamily\bfseries #1}\par\nobreak\smallskip\noindent}
\newcommand{\heading}[1]{\section*{\color{pine}#1}\noindent}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\sffamily\color{pine}THE FAE FIREHOUSE\hfil MATHEMATICS\quad /\quad ZEROTH}\let\@evenhead\@oddhead\def\@oddfoot{\footnotesize\sffamily\color{pine}Reading edition 01\quad /\quad 1 January 2027\hfil A Bow on Zeroth\quad /\quad \thepage}\let\@evenfoot\@oddfoot}
\makeatother
\hypersetup{pdftitle={A Bow on Zeroth: The depth of a turn},pdfsubject={Mathematics: reading edition},pdfauthor={}}
\begin{document}
\color{charcoal}
{\color{pine}\hrule height 1pt}\vspace{12pt}
{\fontsize{23}{27}\selectfont\bfseries A Bow on Zeroth\par}
{\sffamily\large\color{pine}The depth of a turn\par}
\medskip
\smallskip
{\small\textbf{Abstract.} On a triangular lattice with two spins, a turn at the centre of a legal star is possible exactly when its seven lifted sites lie on a sphere at some positive height scale. We derive the scale, the two poles and the cube without assuming a cube. A second, explicitly added rule uses two marked substitution rows to select poles. We prove the resulting spin field has no nonzero translation period and exhibit periodic fields when that extra rule is removed.\par}
\medskip
\heading{Seven places, eight positions}
Six neighbours stay put. The site they surround changes state. Looking straight down, all seven places are still occupied. What extra position did the drawing lose?

The question comes from the triangular spin picture of Ormsby \cite{ormsby}. We take that picture as the starting object. Write the triangular lattice in a basis of length $D>0$ at $60^\circ$. A spin is a bit at a site. Require that every elementary triangle contains both bits. A \emph{star} consists of a centre and its six neighbours. Turning a centre means changing only its bit. The retained configuration, the centre together with the neighbours which permit its return, is the sense of Zeroth used here.

\panel{Derive the height before drawing the solid}
Direct edges in the three coordinate directions
\[
                  (1,0),\quad (-1,1),\quad(0,-1).
\]
Each triangle can be traversed along the arrows. Set the change of height on an arrow to $h>0$ for unequal spins and $k$ for equal spins, with the opposite change backwards. A mixed triangle has two unequal sides and one equal side. Closing it forces $2h+k=0$. Conversely $k=-2h$ closes every mixed triangle, and an all-equal triangle would have sum $-6h$. In the full planar lattice every finite closed walk is an integer sum of face boundaries: split at repeated vertices and sum the triangles inside each resulting simple cycle. Hence this rule gives a height function unique up to translation.

\begin{theorem}[Local sphere test]
In a legal star the central bit can turn if and only if some positive $h$ places its seven lifted sites on a common round sphere. The unique scale, radius and distance between the two possible lifts of the centre are
\[
               h=D/\sqrt2,\qquad R=3h/2,\qquad 2R=3h.
\]
\end{theorem}
The claim concerns one sphere per turnable star, not one sphere through a whole tiling. We prove both directions before using the test to build a field.

\newpage
\heading{The eighth position}
\begin{proof}
Both central bits are possible exactly when consecutive neighbours always differ. Indeed an equal adjacent pair rules out one central bit, and a mixed adjacent pair admits either. Thus turnability is alternation around the ring.

Set the current centre at the origin in three dimensions. If two opposite neighbours have the same bit, their height increments from the centre have opposite signs and equal magnitude. So do their planar vectors. Their lifts are opposite vectors. A line meets a sphere in at most two points, and cannot contain these two points and the intervening centre on that sphere.

If the seven sites are on a sphere, therefore, each opposite pair differs. Precisely three neighbours agree with the centre. No two of those can be consecutive, since the triangle would be monochromatic. Three nonconsecutive choices on a six-cycle must alternate.

Conversely, for an alternating ring, reverse the vertical axis if necessary. The neighbours form two centred equilateral triples at heights $h$ and $2h$, each of horizontal radius $D$. This follows from the alternating arrow directions and the two possible changes $h,-2h$. Equidistance from the first triple puts a putative sphere centre on the axis, say at height $c$. Since the present site has height zero, the radius is $|c|$. The two triples require
\[
          D^2+h^2=2ch,\qquad D^2+4h^2=4ch.
\]
Subtract twice the first from the second to get $2h^2=D^2$. Substitution yields $c=3h/2$. This gives a sphere, with the other pole at height $3h$. Relative to that pole, the increments to the two triples are $-2h$ and $-h$. These are exactly the jumps after the flip, with the neighbours fixed.
\end{proof}

\panel{Recovering a cube}
Let $p_1,p_2,p_3$ be the planar vectors of the lower triple. They sum to zero. The lifted vectors $w_i=(p_i,h)$ have equal length and pairwise inner products $-D^2/2+h^2=0$. Their pair sums make the upper triple, and their total is the second pole. The eight subset sums are the corners of a cube. Compare the classical lozenge lifting picture \cite{borodin}.

In this basis projection along the body diagonal has the same fibres as $(a,b,c)\mapsto(a-c,b-c)$. Two binary addresses with the same image differ by a multiple of $(1,1,1)$. Only $000$ and $111$ can be distinct and have that property. Retaining either pole leaves seven distinct planar sites. Keeping both records the turn.

\newpage
\heading{A marked row that cannot repeat}
The local sphere test says nothing yet about periods. For an explicit extra rule we use the following closed part of a directed-edge transcription. We give every image so the calculation does not require access to the larger substitution. Its geometric motivation is the CASPr setting of \cite{caspr}; the numbers below are our labels, not a quotation of their labelling.

\begin{center}\small
\begin{tabular}{r@{$\ \mapsto\ $}l@{\qquad}r@{$\ \mapsto\ $}l@{\qquad}r@{$\ \mapsto\ $}l}
\toprule
36&40 51 41 38&42&46 48 47 44&48&39 40 51 41 38\\
37&39 40 51 41&43&45 46 48 47&49&37 38 50 39 36\\
38&38 50 39 36&44&44 53 45 42&50&47 36 49 37 46\\
39&37 38 50 39&45&43 44 53 45&51&45 46 48 47 44\\
40&36 49 37 46&46&42 52 43 40&52&43 44 53 45 42\\
41&47 36 49 37&47&41 42 52 43&53&41 42 52 43 40\\
\bottomrule
\end{tabular}
\end{center}
Write $\sigma$ for substitution by concatenation. Keep the letters until after substitution, then read $48,\ldots,53$ as one and all others as zero. Every image has one mark. Unmarked images have length four; marked images have length five. For $\sigma^n(41)$, length $K_n$ and mark count $M_n$ satisfy
\[
 (K_0,M_0)=(1,0),\qquad (K_{n+1},M_{n+1})=(4K_n+M_n,K_n).
\]
Repeat a nonempty finite seed cyclically, substitute to depths tending to infinity, choose any origins and take a two-sided limit of the mark sequences. Such a subsequence exists by successive extraction on finite windows.

\begin{lemma}
Every such limit has no nonzero period.
\end{lemma}
\begin{proof}
Every fourth image contains $41$. To verify, start with $S_0=\{41\}$ and take $S_{j+1}=\{e:\sigma(e)\text{ contains a letter in }S_j\}$. The displayed table gives $S_4$ equal to the alphabet. Fix $n$. Every interval longer than $2\cdot 5^{n+4}$ in a sufficiently deep row contains a whole level-$(n+4)$ block and therefore the marked image of $\sigma^n(41)$. The same finite-window statement holds in the limit.

For a positive period $p$ with $r$ ones per period, the integers $f_n=pM_n-rK_n$ would be bounded: whole periods cancel, leaving fewer than $p$ letters. But $f_{n+2}=4f_{n+1}+f_n$. A uniform absolute bound $B$ gives $4|f_{n+1}|\le2B$, so the tail bound halves at each step. Integrality forces a zero tail, and the recurrence runs backwards. Thus $f_0=-r=0$ and $f_1=p-4r=0$, impossible. A negative period gives a positive one by reversal.
\end{proof}

\newpage
\heading{The added rule, and how to remove it}
Colour $(i,j)$ by $i-j\pmod3$. Put spin zero on class one, spin one on class two, and leave class zero free. Every triangle has all three classes, so is legal. Around every free site the fixed spins alternate. Its two possible positions are the two poles just found.

Each free site has a unique address $(a,b)$ with
\[
           (i,j)=a(1,1)+b(2,-1),\quad b=(i-j)/3,\quad a=j+b.
\]
Choose any two rows $u,v$ from the lemma. With $\oplus$ denoting addition modulo two, impose the following rule on the free spins:
\[
 s(a+1,b)\oplus s(a,b)=u(a),\qquad s(a,b+1)\oplus s(a,b)=v(b).
\]
\begin{proposition}
A choice of one free spin determines exactly one such field. It has no nonzero translation period.
\end{proposition}
\begin{proof}
Integrate $A(a+1)=A(a)\oplus u(a)$ and $B(b+1)=B(b)\oplus v(b)$ in both directions. Then $s(a,b)=A(a)\oplus B(b)$ works. Fixing $s(0,0)$ fixes the field since any two solutions have constant difference on the connected address grid.

A spin-preserving lattice translation permutes the three colour classes. The free class is nonconstant, since a constant free field would have zero difference rows. It must map to itself. Thus the translation is $(m,n)$ in free addresses. Taking the two differences of the translated spins makes $m$ a period of $u$ and $n$ a period of $v$. Both vanish by the lemma.
\end{proof}

The height assignment is simultaneous. In units of $h$, put classes one and two at heights one and two. Put a free spin one at zero and a free spin zero at three. Each directed edge advances the colour by one and gives exactly the required jump. Without the added rule one may set every free bit to zero. The result is periodic and every free star still passes the local sphere test. Thus neither aperiodicity of the two original shapes nor a global common sphere follows from this argument.

\panel{Scope and sources}
The spin question and retained configuration are due to Entile InStein. Einbow supplied the lift and marked extension, using the earlier rim work of Zed. Lean 4.35.0 checked the discrete implications in \texttt{Lift}, including \texttt{diameter\_test}, \texttt{blockLaw} and \texttt{rowRigid}. The scale identities are cleared algebraic relations; the Euclidean sphere and the passage to a limit are arguments above.

\end{document}